\documentclass{amsart}

\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The gem-complexity of the four-torus},
  pdfauthor={Kachon Ng},
  pdfsubject={Minimal crystallizations and balanced simplicial cell
    decompositions of the four-torus},
  pdfkeywords={Gem-complexity, crystallizations, four-torus,
    graph-encoded manifolds, balanced simplicial cell decompositions,
    cup products},
  pdfinfo={
    MSC2020={Primary 57Q15. Secondary 57K40, 57M15, 05E45},
    arXivPrimaryClass={math.GT},
    arXivCrossList={math.CO}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{T^4}
\newcommand{\Nmin}{N_{\min}}
\newcommand{\Cset}{\mathcal C}
\newcommand{\spn}[1]{\langle #1\rangle}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}

\begin{document}

\title{The gem-complexity of the four-torus}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}

\begin{abstract}
We prove that the standard PL four-torus has minimum
crystallization order $N_{\min}(T^4)=120$ and gem-complexity
$k(T^4)=59$. Up to isomorphism and permutation of colors, the
unique minimizer is the Cayley graph of $S_5$ generated by the
five transpositions along a cycle. The four-torus also uniquely
minimizes gem-complexity among closed connected PL four-manifolds
admitting four square-zero classes of degree one over
$\mathbb F_2$ with nonzero product. On $v\ge5$ vertices, balanced
simplicial cell decompositions of the topological four-torus
realize exactly the even facet numbers at least $120+2(v-5)$.
Equality holds precisely for decompositions obtained from the
five-vertex staircase quotient by $v-5$ successive $0$--$2$ vertex
moves. To prove the lower bound, we use cup
products to assign a matrix to each triangle on three fixed
colors. Projection onto alternating matrices reduces the problem
to a sharp support bound for the exterior product.
\end{abstract}

\maketitle

\section{Introduction}

For the standard PL four-torus we prove $\Nmin(\T)=120$ and
$k(\T)=59$. The five-vertex staircase decomposition has $120$
facets, so its dual crystallization has order $120$ \cite{AB,ACG}.
The lower bound of Basak and Casali \cite[Theorem~1]{BC} gives
order at least $70$. We close this gap and prove uniqueness
without assuming symmetry.

A crystallization of a closed connected piecewise linear (PL)
$d$-manifold $M$ is a connected loopless $(d+1)$-regular multigraph
with a proper edge coloring by $d+1$ colors. Its associated
simplicial cell complex must be PL homeomorphic to $M$ and have
one vertex of each color. Each graph vertex represents a
$d$-simplex, or \emph{facet}, of the decomposition.
Distinct cells may have the same vertex set.
By Pezzana's theorem \cite{Pezzana} every such manifold admits a
crystallization. Write $\Nmin(M)$ for the minimum graph order and
$k(M)=\Nmin(M)/2-1$ for the \emph{gem-complexity} of $M$.

\begin{theorem}\label{thm:main}
For the standard PL four-torus $\T=\R^4/\Z^4$,
\[
                       \Nmin(\T)=120,\qquad k(\T)=59 .
\]
The minimizing graph is unique up to isomorphism and a permutation
of the colors. It is the Cayley graph of $S_5$ with one color for
each of the five transpositions
\[
                    (1\,2),\quad(2\,3),\quad(3\,4),\quad(4\,5),\quad(5\,1).
\]
\end{theorem}

The upper bound $\Nmin(T^d)\le(d+1)!$ comes from the staircase
subdivision of the unit cubes in $\R^d$. One takes the quotient
by the sublattice of $\Z^d$ on which the coordinate sum vanishes
modulo $d+1$. See Dilks, Petersen, and Stembridge
\cite[\S2.4]{DPS} for the type $A$ Steinberg torus and Avvakumov
and Karasev \cite[Proposition~3.1]{AK} for the lattice construction.
The graph on permutations with cyclically adjacent transpositions
appears in Murai \cite[\S5]{MuraiJ}.

A crystallization is \emph{Cayley} if its vertices can be identified
with the elements of a group so that each color acts by right
multiplication by an involution. Agarwal, Chbili, and Gupta
\cite[Lemma~4.2 and Theorem~5.4(iii)]{ACG} identify the graph
above with the dual of the staircase quotient and classify the
Cayley crystallizations of tori of dimension at least three.
Theorem~\ref{thm:main} shows that minimality forces this Cayley structure.

For the three-torus, Basak and Datta \cite[Theorem~6(i) and
Lemma~23]{BD} gave a group-theoretic proof that the minimum
crystallization order is $24$ and the minimizer is unique. In dimension
four the estimate of \cite[Theorem~1]{BC} is
\[
             k(M)\ge3\chi(M)+10\rank\pi_1(M)-6 ,
\]
where the rank is the minimum size of a generating set. For $\T$
it gives $k\ge34$. Agarwal and Basak \cite[Theorem~4]{AB}
determined the regular genus of $\T$ to be $16$ using a
crystallization of order $120$.

Only part of the cohomology ring is needed for the lower bound.

\begin{theorem}\label{thm:cohom}
Let $M$ be a closed connected PL four-manifold. Suppose there are
classes $\xi_1,\ldots,\xi_4\in H^1(M;\F)$ such that
\begin{equation}\label{eq:condition}
       \xi_i^2=0\quad(1\le i\le4),\qquad
       \xi_1\xi_2\xi_3\xi_4\ne0 .
\end{equation}
Then $k(M)\ge59$, with equality if and only if $M$ is PL
homeomorphic to the standard four-torus.
\end{theorem}

A map $M\to\T$ of mod-two degree one gives \eqref{eq:condition}
by pullback. For example, $\T\#(S^1\times S^3)$ admits such a pinch
map and has Euler characteristic $-2$, so its gem-complexity is at least $60$.

For arbitrary simplicial cell decompositions, Avvakumov and
Karasev \cite[Corollary~1.2]{AKtop} obtain a lower bound of
$2^4=16$ four-simplices from a nonzero product of four mod-two
classes of degree one. See also \cite[Theorem~1.1]{AK} for products
in arbitrary positive degrees. Dropping the square conditions from
Theorem~\ref{thm:cohom} would allow all four classes to equal the
generator of $H^1(\mathbb{RP}^4;\F)$. Its fourth power is nonzero,
yet $\mathbb{RP}^4$ has a crystallization of order $16$
\cite[Lemma~4.1]{ACG}.

Murai \cite[Problem~7, p.~398]{MuraiO} asked whether every simplicial
cell decomposition of the $d$-torus has at least $(d+1)!$ facets.
See also \cite[Problem~3.4, p.~97]{MuraiJ}.
Call such a decomposition \emph{balanced} if its vertices admit
a coloring by $d+1$ colors that is injective on every simplex.
Writing $f_i$ for the number of $i$-cells, we obtain the following
sharp answer in the balanced case for $d=4$.

\begin{theorem}\label{thm:balanced}
For a closed connected topological four-manifold satisfying
\eqref{eq:condition}, every balanced simplicial cell decomposition
with $v$ vertices satisfies
\begin{equation}\label{eq:sharp}
                        f_4\ge120+2(v-5).
\end{equation}
For the four-torus and each integer $v\ge5$, the facet numbers of
balanced decompositions on $v$ vertices are precisely the even
integers satisfying \eqref{eq:sharp}. All occur in the standard
PL structure.
\end{theorem}

Every five-vertex decomposition is balanced. For larger $v$ we
require a global coloring. On $\T$ the bounds of Klee
\cite[Theorem~5.3]{Klee} and Murai and Novik \cite[Theorem~1.3]{MN}
give $f_4\ge70+2(v-5)$, as we explain in Section~\ref{sec:faces}.
Theorem~\ref{thm:classify} shows that equality in \eqref{eq:sharp}
forces the standard PL four-torus and classifies the decompositions
by a move adding one vertex and two facets.

\subsection*{Outline of the argument}
Suppose a crystallization of $\T$ has at most $120$ vertices. A count
of faces gives a pair of colors, say $3,4$, with at most seven
edges between them in the cell decomposition. Four cocycles label
edges by vectors in $\F^4$. For each triangle on the other three
colors, we sum a tensor product of two labels over its incident
facets to obtain a matrix. A matrix of rank $k>0$ requires at least
$2(k+1)$ incident facets. If there are $s$ nonzero matrices, of
which $r$ have rank one, the number of facets satisfies $N\ge6s-2r$.

Two features of the cohomology ring control the rank-one terms.
First, the fourfold cup product is the determinant. It implies
that every projection onto alternating matrices leaves at least
twenty nonzero images. Second, squares of degree-one classes
vanish. Together with the seven-edge bound this confines the
matrices modulo alternating matrices to a space of dimension at most
two. We can then choose a projection that kills at least a third of
the rank-one matrices. It follows that $20\le s-r/3\le N/6$.

For general $M$, more edges may be needed. We label each edge by
the values of cocycles representing a basis of $H^1(M;\F)$.
Only the four distinguished classes enter the matrices. Each extra
class gives one more independent equation on the opposite edges.

Sections~\ref{sec:top} and~\ref{sec:lower} carry out this reduction.
Section~\ref{sec:support} proves the support estimate. At equality,
the labels along a path through the five colors identify the facets
with permutations of five symbols. Adjacency exchanges cyclically
consecutive positions, as we show in Section~\ref{sec:unique}.
Section~\ref{sec:faces} reduces the balanced case to five
vertices by cancelling $1$-dipoles. To classify equality we study
edge cuts in the resulting graphs. The proofs use no computer
enumeration.

\section{Colored decompositions and the cup product}\label{sec:top}

\subsection{Colored graphs and incidence counts}
We use simplicial cell complexes in the sense of \cite{Murai}.
These are finite regular cell complexes built from simplices by
affine identifications of faces. Each closed simplex is embedded,
and an intersection of two closed simplices can be a union of faces.
For a regular CW presentation we use the affine realization of its
face poset. Both realizations admit the order complex of the
nonempty faces as a subdivision, obtained by coning each subdivided
cell boundary. We count cells individually, even when their
vertex sets coincide.

Let $\Cset=\{0,1,2,3,4\}$. A connected loopless $5$-regular
multigraph $\Gamma$ with a proper edge coloring by $\Cset$ encodes
a complex $K(\Gamma)$ as follows. Take one $4$-simplex with vertex
colors $\Cset$ at each graph vertex. For each graph edge of color
$c$, identify the two tetrahedra opposite $c$ by the color-preserving
map. Every identification preserves barycentric coordinates indexed
by colors, so each simplex embeds. For $S\subseteq\Cset$ write
$\Gamma_S$ for the spanning subgraph of edge colors in $S$.
For $\varnothing\ne I\subseteq\Cset$ we have a bijection
\begin{equation}\label{eq:residue}
 \{\text{cells with vertex colors }I\}
 \longleftrightarrow
 \{\text{components of }\Gamma_{\Cset\setminus I}\}.
\end{equation}
Indeed, the gluings carrying such a face from one facet to another
are precisely those of colors outside $I$.

If $K(\Gamma)$ is PL homeomorphic to $M$, the graph is a \emph{gem}
of $M$. It is a \emph{crystallization} if it is also \emph{contracted},
meaning that $\Gamma_{\Cset\setminus\{c\}}$ is connected for every $c$.
By \eqref{eq:residue} this amounts to $f_0=5$.
Every color class of graph edges is a perfect matching. In particular
the order $N=|V(\Gamma)|=f_4$ is even.

Conversely a balanced simplicial cell decomposition of a closed
connected topological $4$-manifold gives such a graph by duality.
The graph recovers all face identifications, as in
\cite[Proposition~4.1]{Murai}. Here is the local argument. Every
maximal cell has dimension four by local dimension. For a proper
$q$-face, the link has one cell for each strict coface. At an
interior point of the face, a neighborhood is the product of an
open $q$-ball with the open cone on the link. Local homology shows
that this link has the mod-two homology of $S^{3-q}$. In particular
each tetrahedron lies in two distinct facets.
In a positive-dimensional link the sum of the facets in each
component of facet adjacency is a nonzero top cycle over $\F$.
Their supports are disjoint and there are no higher cells.
Since the top Betti number is one, there is just one component.
For a tetrahedron the two facets are adjacent across that
tetrahedron. Thus facets through each face are connected by
adjacencies through it. Applying the same cycle argument to the
whole manifold gives connectedness of the dual graph.

Let $M$ be the underlying manifold and $\chi=\chi(M)$.
Tetrahedral incidences and the Euler characteristics of the vertex
links give
\[
  2f_3=5N,\qquad 2f_1-3f_2+4f_3-5N=0.
\]
In the second identity each $i$-cell for $i\ge1$ contributes to
the links of its $i+1$ vertices. Together with Euler's formula
this gives
\begin{equation}\label{eq:euler}
           N=2f_1-6f_0+6\chi,\qquad
           f_2=f_1+3N/2-f_0+\chi .
\end{equation}

Write $e_{ij}$ for the number of edges of the complex with endpoint
colors $i,j$ and $t_{ijk}$ for the number of triangles on colors
$i,j,k$. Thus $f_1=\sum_{i<j}e_{ij}$. If $\ell,m$ are the two
colors complementary to $i,j,k$, then
\begin{equation}\label{eq:triangle}
          t_{ijk}=e_{ij}+e_{ik}+e_{jk}+e_{\ell m}-f_0+\chi.
\end{equation}
Indeed, the links of the vertices of color $\ell$ have in total
$d_\ell=\sum_{s\ne\ell}e_{\ell s}$ vertices and $N$ tetrahedra.
By incidence and Euler characteristic they have $d_\ell+N$ edges,
which count the triangles through color $\ell$. Triangles through
both $\ell,m$ correspond to vertices in the links of the
$e_{\ell m}$ edges. Each such link has Euler characteristic two
and each of its edges belongs to two triangles, so it has two
vertices more than half its number of triangles. These links have
$N$ triangles in total. Inclusion-exclusion gives
\[
 t_{ijk}=f_2-(d_\ell+N)-(d_m+N)+(2e_{\ell m}+N/2),
\]
which yields \eqref{eq:triangle} by \eqref{eq:euler}.

\subsection{Cochains and labels}
Suppose $M$ satisfies \eqref{eq:condition}. Write
$\nu=\dim H^1(M;\F)$. The classes $\xi_i$ are independent,
as one sees by multiplying a relation by the complementary
three classes. Similarly the six classes $\xi_i\xi_j$ for $i<j$
are independent in degree two, by pairing with the complementary
products. Mod-two Poincar\'e duality gives
\begin{equation}\label{eq:chi}
          \nu\ge4,\qquad
          \chi=2-2\nu+\dim H^2(M;\F)\ge8-2\nu .
\end{equation}
For $\T$, the coordinate classes satisfy \eqref{eq:condition}
with $\nu=4$ and $\chi=0$ by the exterior algebra description of
its cohomology \cite[\S3.2]{Hatcher}.

Order the vertices of every facet by color, giving an ordered
$\Delta$-complex. Write $Z$ for the sum of all facets over $\F$.
This is a cycle because the tetrahedra are paired, and on $M$ it
represents the mod-two fundamental class. Extend the four classes
to a basis of $H^1(M;\F)$ and represent it by the coordinates
of a cocycle $\widehat\alpha$ with values in $\F^\nu$.
For instance, restrict singular cocycles to the ordered characteristic
simplices. Restriction commutes with the coboundary and the
Alexander--Whitney cup product, since the ordered face maps agree
under the gluings. The classes remain independent by the comparison
of simplicial and singular homology \cite[Theorem~2.27]{Hatcher}
and duality over $\F$.

Let $\alpha$ be the first four coordinates of $\widehat\alpha$.
Put $V=\F^4$, $L=V^*$ and let $\Omega$ be the determinant on $L^4$.
By \eqref{eq:condition} the fourfold product on the span of the
$\xi_i$ is alternating and takes value one on the ordered basis
when evaluated on $Z$. Hence, for all $x,y,z,w\in L$,
\begin{equation}\label{eq:cup}
 \big\langle (x\alpha)\smile(y\alpha)\smile(z\alpha)\smile(w\alpha),
             Z\big\rangle=\Omega(x,y,z,w).
\end{equation}
Also, for every symmetric bilinear form $B$ on $V$, there is a
scalar $1$-cochain $\beta_B$ satisfying
\begin{equation}\label{eq:square}
                      \delta\beta_B=B(\alpha\smile\alpha).
\end{equation}
Here the right side on an ordered triangle $[i,j,k]$ is
$B(\alpha([i,j]),\alpha([j,k]))$. Its class vanishes since the
diagonal terms are squares and the two terms for each off-diagonal
pair cancel. We choose $\beta_B$ linearly in $B$ by first choosing
it on a basis.

For a facet $\sigma$, put $u_0=0$ and $u_i=\alpha([0,i])$ for
$i=1,\ldots,4$, using the edges of $\sigma$. The cocycle identity
gives $\alpha([i,j])=u_i+u_j$. In a sum over facets, any expression
in the four labels that omits one $u_i$ for $i>0$ contributes zero.
Indeed, pairing facets across the tetrahedron missing $i$ preserves
the other three labels. We will use this cancellation repeatedly.

\begin{lemma}\label{lem:det}
With $(a,b,p,q)=(u_1,u_2,u_3,u_4)$ in each facet, we have
\begin{equation}\label{eq:star}
  \sum_{\sigma} x(a)y(b)z(p)w(q)=\Omega(x,y,z,w)
                     \qquad (x,y,z,w\in L).
\end{equation}
\end{lemma}

\begin{proof}
By the simplicial cup formula the left side of \eqref{eq:cup} is a sum
over facets of $x(a)y(a+b)z(b+p)w(p+q)$. Its expansion contains
$x(a)y(b)z(p)w(q)$ and seven other terms. In each of the latter, let $i$
be the largest index for which $u_{i-1}$ is used in place of $u_i$. That
term omits $u_i$ and cancels. This proves \eqref{eq:star}. For the
corresponding determinant expansion over $\R$ see Avvakumov and Karasev
\cite[proof of Theorem~1.3, (2.2)]{AK}. Over $\F$ we will use both the
cancellations along faces and the primitives in \eqref{eq:square}.
\end{proof}

For contracted graphs we can use all the coordinates of
$\widehat\alpha$ to count edges. We give a cochain proof that restriction
to each pair of colors detects every degree-one class. For the
fundamental group see Gagliardi's presentation
\cite[Proposition~14]{BD} and Klee's edge-path argument
\cite[Lemma~5.2(d)]{Klee}.

\begin{lemma}\label{lem:span}
Suppose $\Gamma$ is contracted and the $\nu$ components of
$\widehat\alpha$ are independent modulo coboundaries. For each
pair of colors $i,j$, the labels of its edges under
$\widehat\alpha$ affinely span $\F^\nu$. In particular
$e_{ij}\ge\nu+1$, and the projected labels under $\alpha$ affinely
span $V$.
\end{lemma}

\begin{proof}
Let $\lambda$ be a linear combination of the components that is
constant on the edges of colors $i,j$. Subtract a coboundary so
that it vanishes there. For $c$ distinct from $i,j$, the two edges
on $i,c$ and $j,c$ in any facet have the same value, by the
triangle identity. Crossing a tetrahedron missing any color other
than $c$ preserves at least one of these two edges. Since the graph
with color $c$ deleted is connected, their common value depends
only on $c$. Assign this value to the vertex of color $c$, and
assign zero to the vertices of colors $i,j$. The coboundary of
this assignment agrees with the adjusted cocycle on all edges,
by the triangle identities through $i$. Thus $\lambda$ represents
zero, so the linear combination was trivial.
\end{proof}

We may use the same edge labels in any color order. Indeed, an
edge and its reversal sum to a null-homologous cycle over $\F$,
so a singular cocycle takes the same value on both. The cup
cochains may change, and we choose the primitives $\beta_B$ anew
for each order. For a fixed order,
Lemma~\ref{lem:det} uses only the colored gluings, the cocycle
identity and \eqref{eq:cup}. Lemma~\ref{lem:span} also holds
without a manifold assumption. We will use these facts after
graph moves in Section~\ref{sec:faces}.

\section{Matrices on triangles and the lower bound}\label{sec:lower}

Arrange the triangles on colors $0,1,2$ in an array. The edge on
$0,1$ specifies the row and the edge on $0,2$ the column. Several
triangles may have the same two edges. The following result, proved
in Section~\ref{sec:support}, counts the entries needed to represent
the exterior product. Let $W=\bigwedge^2 L$, and for
$h\in L$ write
\[
            E_h\colon L\longrightarrow W,\qquad y\longmapsto h\wedge y .
\]
For $h\ne0$ this map has kernel $\spn h$ and rank three.

\begin{proposition}[Support of the exterior product]\label{prop:support}
Let a finite set $\mathcal T$ be partitioned into rows indexed
by $I$ and also into columns indexed by $J$. Give row $i$ the label
$a_i\in V$ and column $j$ the label $b_j\in V$. For $\tau\in\mathcal T$
write $i(\tau),j(\tau)$ for its row and column. Put
$a_\tau=a_{i(\tau)}$ and $b_\tau=b_{j(\tau)}$. Labels may repeat,
and several entries can occupy the same position.
Suppose $P_\tau\in W$ sum to zero on every row and every column,
and
\begin{equation}\label{eq:wedge}
       \sum_{\tau\in\mathcal T} x(a_\tau)y(b_\tau)P_\tau
                  =x\wedge y\qquad (x,y\in L).
\end{equation}
Define the row maps $T_i\colon L\to W$ by
\begin{equation}\label{eq:rowmap}
       T_i(y)=\sum_{\tau:\,i(\tau)=i} y(b_\tau)P_\tau .
\end{equation}
Then at least $20$ of the $P_\tau$ are nonzero, counting entries
individually. If exactly $20$ are nonzero and $|I|\le7$, precisely
five rows contain a nonzero entry. On each of these rows $T_i=E_h$
for some $h\ne0$.
\end{proposition}

\begin{remark}\label{rem:sharp}
The bound is sharp. Take the same affine basis $a_1,\ldots,a_5$
of $V$ on both sides of a $5$-by-$5$ array. For each $i$, extend
the indicator of $a_i$ on this basis to an affine function on $V$,
and write $h_i$ for its linear part, or \emph{slope}. Interpolation
gives $\sum_i h_i=0$ and $\sum_i x(a_i)h_i=x$ for $x\in L$.
Thus $P_{ij}=h_i\wedge h_j$ satisfies the hypotheses. The only
relation among the five slopes is their sum, since only constant
functions have zero slope. The $20$ off-diagonal entries are
therefore nonzero.

Some restriction on the rows is needed in the equality statement.
Keep the five columns but use ten rows, one for each unordered pair
$\{i,j\}$ with $i\ne j$, labeled by $a_i+a_j$. In that row put
$h_i\wedge h_j$ in columns $i$ and $j$ and zeros elsewhere.
Both cancellations hold, and in column $j$ we have
\[
 \sum_{i\ne j} x(a_i+a_j)\,h_i\wedge h_j=x\wedge h_j.
\]
Summing with weights $y(a_j)$ gives \eqref{eq:wedge}. There are
again $20$ nonzero entries, but now all ten rows are occupied.
Each row map $y\mapsto y(a_i+a_j)\,h_i\wedge h_j$ has rank one.
\end{remark}

\subsection{The matrices}\label{sec:matrices}
For the rest of this section let $\Gamma$ be contracted.
Fix a color order and a $1$-cocycle $\widehat\alpha$ with $\nu\ge4$
coordinates independent modulo coboundaries. Suppose its first
four coordinates $\alpha$ satisfy \eqref{eq:cup} and admit
primitives $\beta_B$ as in \eqref{eq:square} for all symmetric $B$.

Take for $\mathcal T$ the set of triangles of colors $0,1,2$.
Rows and columns are the edges of colors $0,1$
and $0,2$, respectively, and a triangle is placed at its two edges
of these types. The labels $a_\tau,b_\tau$ are the values of
$\alpha$ on those edges. Let $\mathcal M=V\otimes V$, regarded as the space
of bilinear forms on $L$. Write $\mathcal A\subset\mathcal M$ for
the subspace of alternating forms. These are the symmetric
matrices with zero diagonal in characteristic two. The map
\[
      D\colon W\xrightarrow{\;\sim\;}\mathcal A,\qquad
      D(x\wedge y)=\Omega(x,y,\cdot,\cdot)
\]
is an isomorphism, since it takes the six basis wedges to the
six complementary elementary alternating matrices.

Using the notation of Lemma~\ref{lem:det}, assign to $\tau$ the
matrix
\[
                       M_\tau=\sum_{\sigma\supset\tau} p\otimes q .
\]
These matrices sum to zero on every row by pairing across
tetrahedra missing color $2$, and on every column by pairing
across those missing color $1$. By \eqref{eq:star},
\begin{equation}\label{eq:mattensor}
           \sum_{\tau\in\mathcal T} x(a_\tau)y(b_\tau)M_\tau
                               =D(x\wedge y).
\end{equation}
For any linear projection $\pi$ onto $\mathcal A$, the entries
$P_\tau=D^{-1}\pi(M_\tau)$ thus satisfy Proposition~\ref{prop:support}.
In particular, $\pi(M_\tau)\ne0$ for at least $20$ triangles $\tau$.
We next restrict how far the matrices can lie outside $\mathcal A$
by looking at the edges opposite the triangles.

\begin{lemma}\label{lem:quot}
The images of the $M_\tau$ in $\mathcal M/\mathcal A$ span a
space of dimension at most $e_{34}-\nu-1$.
\end{lemma}

\begin{proof}
Let $E$ be the set of edges of colors $3,4$, with full labels
$d_e=\widehat\alpha(e)$. For each $\tau$ let $c_\tau(e)$ be the parity
of the number of facets containing both $\tau$ and $e$. Among the facets
containing $\tau$, every label $\widehat\alpha([0,3])$ occurs evenly by
pairing across the face missing $4$. The same holds for
$\widehat\alpha([0,4])$ by pairing across the face missing $3$. Since
$d_e$ is the sum of these labels on each incident facet,
\[
             \sum_{e\in E} c_\tau(e)=0,\qquad
             \sum_{e\in E} c_\tau(e)d_e=0.
\]
The space of such relations is the kernel of the matrix with
columns $(1,d_e)$, one per edge even if labels repeat. It has
dimension $e_{34}-\nu-1$ by Lemma~\ref{lem:span}.

To recover the class of $M_\tau$ from $c_\tau$, pair it with a
symmetric bilinear form $B$ on $V$. Apply \eqref{eq:square} to the
triangle $[0,3,4]$ in each incident facet and sum. The terms
$\beta_B([0,3])$ and $\beta_B([0,4])$ cancel by the same facet
pairings, which preserve the actual edges. The term $B(p,p)$
also cancels. Thus
\begin{equation}\label{eq:factor}
 \sum_{e\in E} c_\tau(e)\beta_B(e)
    =\sum_{\sigma\supset\tau} B(p,p+q)
    =\sum_{\sigma\supset\tau} B(p,q)
    =\langle B,M_\tau\rangle .
\end{equation}
The common annihilator in $V\otimes V$ of all symmetric bilinear
forms on $V$ is $\mathcal A$, as is seen by testing diagonal and symmetric
off-diagonal coordinate forms. Thus \eqref{eq:factor} determines the
class of $M_\tau$ linearly from $c_\tau$.
\end{proof}

\subsection{Choosing a projection}
Let $\mathcal U=\mathcal A+\spn{M_\tau:\tau\in\mathcal T}$.
We only need projections $\pi\colon\mathcal U\to\mathcal A$.
Say that $\tau$ \emph{survives} if $\pi(M_\tau)\ne0$.
Rank-one matrices can come from as few as four facets. We will
choose the projection to kill at least a third of these entries.

\begin{lemma}\label{lem:projection}
In a coset of $\mathcal A$ there are at most two rank-one matrices.
If there are two, they are transposes of one another.
\end{lemma}

\begin{proof}
Let $u\otimes v$ and $s\otimes t$ be distinct rank-one matrices whose
sum lies in $\mathcal A$. The sum has rank two, since a nonzero
alternating matrix has even rank. Its column and row spaces are the same
plane $\spn{u,s}=\spn{v,t}$. In the basis $u,s$ of this plane the two
diagonal coefficients vanish and the off-diagonal ones agree. Thus the
sum is $u\otimes s+s\otimes u$. Comparing coefficients gives $v=s$ and
$t=u$. Thus the two matrices are transposes.
\end{proof}

\begin{proposition}\label{prop:lower}
Let $\Gamma$ be contracted and satisfy the cochain hypotheses of
Section~\ref{sec:matrices}. Suppose $e_{34}\le\nu+3$.
Then $N\ge120$. If $N=120$, then
\begin{enumerate}
\item $t_{012}$ is even, with $t_{012}=20$ if $e_{34}\le\nu+2$.
\item $e_{01}=5$ if $e_{01}\le7$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $s$ be the number of nonzero $M_\tau$ and $r$ the number
of rank one. If $M_\tau$ has rank $k>0$, at least $k+1$ distinct
$p$-labels occur among the incident facets. Indeed, for any one such
label $p_0$ we have
\[
   M_\tau=\sum_{\sigma\supset\tau}(p+p_0)\otimes q
\]
since $\sum_{\sigma\supset\tau}q=0$. Its column space is contained
in the span of these translated labels, one of which is zero.
Each label occurs at least twice. Every rank-one matrix
thus requires at least four facets and every matrix of larger rank
at least six. Each facet has one triangle in $\mathcal T$, so
\begin{equation}\label{eq:budget}
                         N\ge6s-2r.
\end{equation}

For a projection $\pi$ put $n_\pi=\#\{\tau\in\mathcal
T:\pi(M_\tau)\ne0\}$. Proposition~\ref{prop:support} applied to
\eqref{eq:mattensor} gives $n_\pi\ge20$ for every $\pi$. Write
$d=\dim(\mathcal U/\mathcal A)$, so $d\le2$ by Lemma~\ref{lem:quot}. A
choice of representatives for a basis of the quotient defines a
projection along their span. No rank-one matrix lies in $\mathcal A$.

If $d=2$, let $r_1\ge r_2\ge r_3$ count the rank-one entries
in the three nonzero classes, with multiplicities. The first two
classes form a basis. Choose as representative of each a most
frequent rank-one entry in it, using any representative when the
count is zero. By Lemma~\ref{lem:projection} this kills at least
\begin{equation}\label{eq:kill}
    \left\lceil\frac{r_1}2\right\rceil+
    \left\lceil\frac{r_2}2\right\rceil
       \ \ge\ \frac{r_1+r_2}2\ \ge\ \frac r3
\end{equation}
entries. If $d=1$ the same choice for the unique nonzero class
kills at least $r/2$ entries, and if $d=0$ then $r=0$. Denote by
$\Pi$ the set of projections so obtained. Include every resolution
of ties, both in ordering the classes and in selecting their
representatives. For every $\pi\in\Pi$, \eqref{eq:budget} now gives
\begin{equation}\label{eq:chain}
                20\le n_\pi\le s-\tfrac13 r\le N/6 .
\end{equation}

Suppose $N=120$. Every inequality in \eqref{eq:chain} is an equality.
Every $\pi\in\Pi$ kills exactly $r/3$ nonzero entries. Equality in
\eqref{eq:budget} forces each $M_\tau$ to have rank one or two, with
exactly four or six facets incident to $\tau$, respectively. Any other
rank would contribute extra facets. Thus $t_{012}=s=20+r/3$. If $d\le1$,
the stronger estimate forces $r=0$. This holds in particular when
$e_{34}\le\nu+2$.

If $r>0$, we must have $d=2$ and equality throughout
\eqref{eq:kill}. Hence $r_1=r_2=r_3$, all three are even, and
$6$ divides $r$. This proves the parity assertion. Moreover each
class must contain two rank-one matrices of equal multiplicity.
Otherwise choosing it in the basis and lifting the more frequent
matrix would kill more than $r/3$ entries. Each rank-one entry
therefore survives some $\pi\in\Pi$, by choosing its class and
lifting the other matrix. All entries of rank at least two survive
every $\pi\in\Pi$, since the chosen rank-one entries already
account for all $r/3$ losses. This last assertion also holds
when $r=0$.

Now suppose $e_{01}\le7$. For each $\pi\in\Pi$ let $T_i^\pi$ be
\eqref{eq:rowmap} formed with $P_\tau=D^{-1}\pi(M_\tau)$.
By Proposition~\ref{prop:support} each row map is zero or some
$E_h$, and it is nonzero exactly on the five rows that survive.
For $\pi,\pi'\in\Pi$ we have
\[
 (T_i^\pi-T_i^{\pi'})(y)=D^{-1}(\pi-\pi')
          \left(\sum_{\tau:\,i(\tau)=i} y(b_\tau)M_\tau\right).
\]
The difference $\pi-\pi'$ factors through $\mathcal U/\mathcal A$,
so the map on the left has rank at most two. Yet the difference
of two maps of the form $E_h$, including $E_0=0$, has rank zero
or three. Thus the same five rows survive for every $\pi\in\Pi$. Every edge
of colors $0,1$ lies in a triangle of $\mathcal T$, and each
triangle survives some projection. Hence there are exactly five
such edges.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorems~\ref{thm:main}
and~\ref{thm:cohom}] Let $\Gamma$ be a crystallization of $M$ satisfying
\eqref{eq:condition}, with $N\le120$. By \eqref{eq:euler} and
\eqref{eq:chi},
\begin{equation}\label{eq:ten}
 f_1=15+N/2-3\chi\le75-3\chi\le51+6\nu<10(\nu+4),
\end{equation}
where the last inequality uses $\nu\ge4$. The ten color pairs
therefore include one with at most $\nu+3$ edges. Place it last
in the color order. The cochains of Section~\ref{sec:top} satisfy
the hypotheses of Proposition~\ref{prop:lower}, so $N\ge120$.
\end{proof}

\begin{proof}[Attainment in Theorem~\ref{thm:main}]
Subdivide the unit cube with lower corner
$u\in\Z^4$ into the $24$ simplices with vertices
\[
             u+\sum_{i=1}^j e_{\pi(i)}\quad (0\le j\le4),
             \qquad \pi\in S_4 ,
\]
where $e_1,\ldots,e_4$ are the standard coordinate vectors.
These subdivisions agree on common faces, since they order the
fractional parts of the coordinates. Color a vertex by its coordinate
sum modulo five and take the quotient by the sublattice
\[
 \Lambda=\{u\in\Z^4:\textstyle\sum_i u_i\equiv0\pmod5\}.
\]
Each simplex has distinct vertex colors and embeds in the quotient.
Indeed, an intersection with a nontrivial translate would contain
a common vertex, identifying two vertices of the simplex.
A basis of $\Lambda$ identifies the quotient with the standard PL
torus. There are five vertex orbits and five cube orbits, giving
$5\cdot4!=120$ facets. Its dual graph is a crystallization.
Hence $\Nmin(\T)=120$ and $k(\T)=59$.
\end{proof}

\section{Support of the exterior product}\label{sec:support}

An occupied row with $n_i$ nonzero entries in
Proposition~\ref{prop:support} has $\rank T_i\le n_i-1$, since
its entries sum to zero. After we combine the maps of rows with
the same label, they still represent $x\mapsto E_x$. When at most
seven distinct labels remain on at least one side,
Lemma~\ref{lem:rankcost} turns the rank bounds into the required
support estimate. When at least eight remain on each side we
use the cycle space of a bipartite graph.

We will use the identities
\[
     \im E_h=h\wedge L,\qquad
     (h\wedge L)\cap(g\wedge L)=\spn{h\wedge g}
                    \quad\text{for independent }h,g\in L.
\]
Both assertions follow by completing $h,g$ to a basis.

\subsection{Ranks of maps differing by an exterior product}
We need two elementary constraints on maps $L\to W$.

\begin{lemma}\label{lem:drop}
Suppose $A(y)=\ell(y)u$ has rank one and $A+E_h$ has rank two,
where $h\ne0$. Then
\[
             u\in h\wedge L,\qquad \ell(h)=0,\qquad
             \ell(v)=1\ \text{ if }\ h\wedge v=u.
\]
In particular $A+E_g$ cannot have rank two for any
$g\notin\spn h$.
\end{lemma}

\begin{proof}
Since $E_h=A+(A+E_h)$ has rank three, its image is the direct
sum of the two images. This gives $u\in h\wedge L$ and $A(h)=0$.
If $E_h(v)=u$, the same direct sum forces $A(v)=u$.
A second rank drop would require $u=h\wedge g$, giving both
$\ell(g)=1$ and $\ell(g)=0$.
\end{proof}

\begin{lemma}\label{lem:matching}
Suppose several rank-two maps $T_i$ satisfy
$T_i+T_j=E_{h_{ij}}$ for $i\ne j$, where for each $i$ any set
of at most three of the $h_{ij}$ is independent. Join $i,j$ if
$T_i(h_{ij})\ne0$. For each joined pair, both images lie in $h_{ij}\wedge L$.
The joined pairs form a matching, and there are at most three
maps. For three maps there is exactly one joined pair.
\end{lemma}

\begin{proof}
Write $K_i=\ker T_i$, a plane. Since
$T_i(h_{ij})=T_j(h_{ij})$, a joined pair has $h_{ij}\notin K_i$.
Consequently
\[
                  \im T_j=E_{h_{ij}}(K_i)\subseteq h_{ij}\wedge L,
\]
as the middle space has dimension two. Interchanging $i,j$ gives
the same inclusion for $\im T_i$. Two pairs at $j$ would
put this image in the intersection of two such spaces, of dimension
one. This proves the matching assertion.

On four indices every vertex would be joined to at least one other,
since a plane cannot contain three independent differences.
Renumber the joined pairs as $12,34$. Now $K_1$ contains
$h_{13},h_{14}$ and $K_2$ contains $h_{23},h_{24}$. Since the map
$h\mapsto E_h$ is injective and linear,
\[
              h_{13}+h_{14}=h_{34}=h_{23}+h_{24}.
\]
Thus $h_{34}$ lies in $K_1\cap K_2$, which is contained in $\ker
E_{h_{12}}=\spn{h_{12}}$. This contradicts the independence of
$h_{12},h_{13},h_{14}$. Finally, with three maps we have
$h_{23}=h_{12}+h_{13}$. If no pair were joined, all three kernels would
contain $\spn{h_{12},h_{13}}$. Then $E_{h_{12}}=T_1+T_2$ would vanish on
that plane.
\end{proof}

\subsection{At most seven labels}

\begin{lemma}\label{lem:rankcost}
Let $a_1,\ldots,a_m$ be distinct elements of $V$, with $m\le7$.
Suppose nonzero linear maps $T_i\colon L\to W$ satisfy
\begin{equation}\label{eq:maps}
              \sum_i T_i=0,\qquad
              \sum_i x(a_i)T_i=E_x\qquad (x\in L).
\end{equation}
Then
\[
                         \sum_i(1+\rank T_i)\ge20.
\]
Equality requires $m=5$, and then each $T_i$ is $E_h$ for some
nonzero $h$.
\end{lemma}

\begin{proof}
The $a_i$ affinely span $V$. Otherwise a nonzero $x$ constant
on all of them would give $E_x=0$. Thus $m\ge5$. Consider the
affine relations
\[
   \mathcal R=\{\lambda\in\F^m:\textstyle\sum_i\lambda_i=0,\
                                      \sum_i\lambda_i a_i=0\}.
\]
This is the kernel of the matrix with columns $(1,a_i)$.
Thus $\dim\mathcal R=m-5$ and $\mathcal R^\perp$ consists of
restrictions of affine functions to the labels. A nonzero
relation has even support of size at least four.

Take a basis of $\mathcal R$ as rows of a matrix, and group
indices by equal columns in this matrix. A zero column makes
the singleton indicator affine. In a group of equal columns
each pair indicator is affine. Here an indicator on the labels
is \emph{affine} if it is the restriction of a function
$a\mapsto h(a)+c$, with slope $h\in L$. The slope is unique,
since the labels affinely span $V$. By \eqref{eq:maps}, the sum
of the maps over a set whose indicator has slope $h$ equals $E_h$. In
particular a zero column gives a map of rank three, and
in a group we have
\begin{equation}\label{eq:diff}
                       T_i+T_j=E_{h_{ij}}\qquad(i\ne j).
\end{equation}
For fixed $i$ every set of at most three of the slopes $h_{ij}$
is independent. Indeed, no nonempty sum of at most three such pair
indicators is constant on $m\ge5$ labels. More generally, we will
test independence of slopes by testing the corresponding indicators
modulo constants.

Within each group at most one map has rank one, since $E_{h_{ij}}$
has rank three. If there is such a map, at most one other has rank
two by Lemma~\ref{lem:drop}. Otherwise at most three maps have
rank two by Lemma~\ref{lem:matching}.

\smallskip
\noindent\emph{Five or six labels.}
For $m=5$ every singleton is affine and all ranks equal three.
For $m=6$ the sole nonzero relation has support of size four
or six. On its support, of size $t$, the ranks sum to at least $3t-3$.
Indeed, if a rank-one map occurs then at most one further map
has rank below three. Otherwise at most three maps have rank two.
In either case the total deficit relative to rank three is at
most three. Each index outside the support has rank
three. Thus for $m=6$ we have $\sum_i(1+\rank T_i)\ge6+15=21$.

\smallskip
\noindent\emph{Seven labels.} There are two basis rows for $\mathcal R$.
The sizes of the three groups of column types $10,01,11$ have pairwise
sums even and at least four, since these sums are the support sizes of
the three nonzero relations. They therefore have the same parity. If
even, none can be zero, and the sizes are $2,2,2$ with one zero column.
If odd, at most one group is a singleton, so the sizes are $1,3,3$. It
remains to exclude a total rank at most $13$ in either case.

Both cases use the following observation. Suppose
$A+B+C=E_h$ is a sum of three rank-one maps with $h\ne0$.
Then $A+E_h=B+C$ has rank at most two and at least $3-1=2$.
By Lemma~\ref{lem:drop}, $A+E_g$ cannot have rank two for
$g\notin\spn h$.

\smallskip
\noindent\emph{Case 1. Three pairs and a zero column.}
Let $p,q,r$ be the slopes of the three pair indicators.
Select one index from each of the three pairs. The corresponding
columns $10,01,11$ sum to zero in $\F^2$, so the indicator of
the selection belongs to $\mathcal R^\perp$ and is affine. Its
slope $x$, together with $p,q,r$, forms a basis of $L$.
Indeed a constant sum of these indicators vanishes at the zero
column. Comparing the two positions in each pair then forces all
coefficients to vanish.

The zero column contributes rank three, and each pair has rank sum
at least three by \eqref{eq:diff}. For total rank at most $13$,
at least two pairs must have ranks $1,2$, say those of slopes $p,q$.
Let $A,B$ be their rank-one members. The third pair has rank
sum at most $13-3-3-3=4$. If it has a rank-one member $C$, then
$A+B+C=E_x$ for the corresponding
selection, contrary to the observation above applied to $A$ and
$g=p$. Thus the two maps of the third pair both have rank two.
Take either as $C$ and again write $A+B+C=E_x$.

By Lemma~\ref{lem:drop}, $\im A\subseteq p\wedge L$,
$\im B\subseteq q\wedge L$, and $A(p)=0$. Evaluate at $r$ and
pass to $\bigwedge^2(L/\spn{p,q})$. The image of $x\wedge r$
is nonzero, so $C(r)\ne0$. The pair $C,C+E_r$ is therefore
joined in Lemma~\ref{lem:matching}, and $\im C\subseteq r\wedge L$.
Now evaluate at $p$ and pass to $\bigwedge^2(L/\spn{q,r})$.
The left side vanishes and $x\wedge p$ survives, a contradiction.

\smallskip
\noindent\emph{Case 2. A singleton and two triples.} Write $Z_0$ for the
singleton map and $B_i,C_j$ for the two triples, with $1\le i,j\le3$.
Each triple has rank sum at least six by the group bounds above. Under
the assumed bound of $13$ on total rank, $Z_0$ must have rank one and
each triple must have ranks $1,2,3$ or $2,2,2$.

Let $b_i$ be the slope of the pair omitting $i$ in the first
triple and $c_j$ the analogous slope in the second triple.
The $b_i$ are the three nonzero vectors of a plane $X$ and the
$c_j$ those of a complementary plane $Y$. Indeed the three pair
indicators in each triple sum to zero, any two are independent,
and the two spaces of indicators have disjoint supports and
vanish at the singleton. Taking the complement of the union of
two such pairs gives
\begin{equation}\label{eq:two-triples}
                      Z_0+B_i+C_j=E_{b_i+c_j}.
\end{equation}
If both triples have a rank-one member, choose these as $B_i,C_j$.
The rank-two neighbor of $B_i$ differs from it by $E_g$ for a
nonzero $g\in X$. Since $g\ne b_i+c_j$, the observation on
three rank-one maps gives a contradiction.

We may therefore assume all $B_i$ have rank two. Take $i$ outside the
unique joined pair in Lemma~\ref{lem:matching}. Then $B_i$ kills $X$,
since both incident differences lie in its kernel. In the other triple
there are $j$ and $k\ne j$ with $\im C_j\subseteq c_k\wedge L$. If the
ranks are $1,2,3$, choose $j$ of rank one and $j'$ of rank two. If all
ranks are two, choose $j,j'$ to be the joined pair. In either case let
$k$ be the omitted index. Since $C_j+C_{j'}=E_{c_k}$, the inclusion
follows from Lemma~\ref{lem:drop} or Lemma~\ref{lem:matching},
respectively. Restrict \eqref{eq:two-triples} to $X$ and pass to
$\bigwedge^2(L/\spn{c_k})$. On the left, $B_i$ vanishes on $X$, and the
image of $C_j$ vanishes in the quotient. Only $Z_0$ can contribute, so
the rank is at most one. On the right, $X$ embeds in $L/\spn{c_k}$ and
the image of $b_i+c_j$ lies outside the image of $X$, since $c_j,c_k$
are independent in $Y$. Wedging with this vector is injective on the
image of $X$, giving rank two. This contradiction proves the lemma.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:support}}
Let $n_i$ count the nonzero entries in row $i$ and put
$n=\sum_i n_i$. If $n_i>0$, their sum is zero, so
$n_i\ge1+\rank T_i$ by \eqref{eq:rowmap}.

For $a\in V$ put $S_a=\sum_{i:\,a_i=a}T_i$. The nonzero $S_a$
satisfy \eqref{eq:maps} by column cancellation and \eqref{eq:wedge}.
By subadditivity of rank,
\[
   \sum_{a:\,S_a\ne0}(1+\rank S_a)
    \le \sum_{i:\,n_i>0}(1+\rank T_i) \le n .
\]
The first inequality is strict if two occupied rows have the same
label or an occupied row has zero map. In either case the number
of summands decreases while the sum of the ranks cannot increase.

If at most seven labels remain, Lemma~\ref{lem:rankcost} proves
the required inequality. Equality then precludes any such merging
or discarding and gives the stated description of the rows.
This deals in particular with $|I|\le7$. The bound also holds
if the analogous procedure on columns leaves at most seven
labels, since $x\wedge y=y\wedge x$ over $\F$.

Suppose at least eight labels remain on each side. Return to
the \emph{original} array, including entries on rows and columns
whose maps vanished. For each label pair $(a,b)$ sum its entries
to obtain $Q_{ab}$. Form a simple bipartite graph on two copies of
$V$ by inserting an edge $ab$ when $Q_{ab}\ne0$. Every nonzero
combined row map $y\mapsto\sum_b y(b)Q_{ab}$ gives a nonisolated
vertex, and likewise for columns. After omitting isolated vertices,
we have $v\ge16$ vertices, $e\le n$ edges and, say, $t$ components.
By row and column cancellation every vertex has degree at least two. The
binary cycle space of the graph maps to $V\otimes V$ by
\[
                     z\longmapsto \sum_{ab} z_{ab}\,a\otimes b .
\]
The image contains the six-dimensional space $\mathcal A$.
In fact, applying each $\lambda\in W^*$ to the summed entries
gives a cycle by cancellation, and its image is the alternating
form $(x,y)\mapsto\lambda(x\wedge y)$ by \eqref{eq:wedge}.
These forms exhaust $\mathcal A$, since $\lambda$ can be chosen
arbitrarily on the six basis wedges.

If $n\le19$, the cycle-space dimension and the minimum component
size give
\[
               6\le e-v+t,\qquad v-13\le t\le v/4 .
\]
Thus $v=16$ or $17$. If $v=16$ and $t=4$, the components are four
squares, giving cycle dimension four. Otherwise $t=v-13$ and
$e=19$. The cycle space then has dimension six, so every cycle
maps to an alternating form. As $6t>v$, some component has fewer
than six vertices. It contains a cycle, necessarily a square. Its image is
$(a+a')\otimes(b+b')$ for two distinct labels on each side.
This is a nonzero rank-one matrix, a contradiction.
\qed

\section{The equality case}\label{sec:unique}

Suppose a crystallization of a manifold satisfying
\eqref{eq:condition} has order $120$. We show that $\nu=4$,
then find four successive color pairs on which the edges carry
affine bases of $V$. These bases will determine all the gluings.

\begin{lemma}\label{lem:betti}
Under these hypotheses, $\nu=4$.
\end{lemma}

\begin{proof}
Suppose $\nu\ge5$. First assume that some $e_{\ell m}\le\nu+2$.
For the complementary colors $i,j,k$, put $\ell,m$ last in the
color order. Proposition~\ref{prop:lower} gives $t_{ijk}=20$.
Each of $e_{ij},e_{ik},e_{jk}$ is at least eight. Indeed, if any
were at most seven we could put it first and deduce that it equals
five, contrary to Lemma~\ref{lem:span}. Every edge count is at
least $\nu+1$. Since $f_0=5$, \eqref{eq:triangle} and
\eqref{eq:chi} now give
\[
\begin{aligned}
 20=t_{ijk}
 &\ge 3\max\{8,\nu+1\}+(\nu+1)-5+(8-2\nu)\\
 &=3\max\{8,\nu+1\}+4-\nu\ge21,
\end{aligned}
\]
where the minimum occurs at $\nu=7$.

Consequently every pair has at least $\nu+3$ edges. By \eqref{eq:ten},
$10(\nu+3)\le51+6\nu$, which forces $\nu=5$. Then $80\le
f_1=75-3\chi\le81$. Since $3$ divides $f_1$, we have $f_1=81$ and
$\chi=-2$. One pair has nine edges and the other nine have eight. Choose
$\ell,m$ sharing exactly one color with the exceptional pair. All four
counts in \eqref{eq:triangle} are eight, giving $t_{ijk}=32-5-2=25$.
This contradicts the parity assertion of Proposition~\ref{prop:lower},
since $e_{\ell m}=8=\nu+3$.
\end{proof}

Thus $\chi\ge0$ by \eqref{eq:chi}, and $f_1=75-3\chi\le75$.

\begin{lemma}\label{lem:path}
There is an order $c_0,c_1,c_2,c_3,c_4$ of the colors such that
$e_{c_{j-1}c_j}=5$ for $1\le j\le4$.
\end{lemma}

\begin{proof}
Call a pair of colors \emph{short} if its edge count is at most
seven. Two disjoint short pairs both have edge count five. Indeed,
we may use either pair in positions $3,4$ and the other in positions
$0,1$ in Proposition~\ref{prop:lower}, choosing the cochains
$\widehat\alpha$ and $\beta_B$ for the respective order.

We claim that two disjoint short pairs exist. If some $e_{\ell m}\le6$,
then $t_{ijk}=20$ for the complementary triple by
Proposition~\ref{prop:lower}. By \eqref{eq:triangle} the three counts
within that triple sum to $25-\chi-e_{\ell m}\le20$, so one of its pairs
is short. Otherwise all ten counts are at least seven and sum to at most
$75$, hence at least five are seven. An intersecting family of pairs on
five colors has size at most four. Indeed, either all pairs share a
color or they are contained in a triangle. This proves the claim.

Call these pairs $01$ and $23$. Now $e_{01}=e_{23}=5$, so
$t_{234}=t_{014}=20$ by Proposition~\ref{prop:lower}.
Equation~\eqref{eq:triangle} gives
\[
                   e_{24}+e_{34}=15-\chi,\qquad e_{04}+e_{14}=15-\chi .
\]
In each sum the smaller term is at most seven and its pair is
disjoint from a short pair. It therefore equals five. These two
pairs, together with $01,23$, give the required path, which after
interchanging the endpoints within the pairs is $0,1,4,2,3$.
\end{proof}

The numerical conditions so far do not force the five-edge pairs
to form a cycle. For instance, take $\nu=4$, $\chi=2$, and set
$e_{04}=15$, $e_{12}=e_{13}=e_{23}=8$ and all other counts $e_{ij}=5$.
Then $f_1=69$, and \eqref{eq:triangle} gives $20$ triangles opposite
each short pair, as required by Proposition~\ref{prop:lower}.
In this formal example the five-edge pairs form $K_{2,3}$. To
determine the graph we now use the labels along the path.

\begin{proof}[Equality in Theorems~\ref{thm:main} and~\ref{thm:cohom}]
Number the colors from zero to four along the path of
Lemma~\ref{lem:path} and form the labels $u_i$ in this order.
In a facet let $v_j=u_{j-1}+u_j$ be the label of its edge on
$j-1,j$. The set $\mathcal S_j$ of possible $v_j$ is an affine basis
of $V$ by Lemma~\ref{lem:span}, since there are just five edges.
For each $s\in \mathcal S_j$ extend its singleton indicator on $\mathcal S_j$ to
an affine function on $V$ and let $h_{j,s}\in L$ be its slope.
The five slopes sum to zero and any four are independent. Indeed,
the only nonempty set of indicators with constant sum is the
whole set.

For fixed $s_j\in \mathcal S_j$, the number of facets with $v_j=s_j$
for every $j$ has parity
\begin{equation}\label{eq:tuple}
                \Omega(h_{1,s_1},h_{2,s_2},h_{3,s_3},h_{4,s_4}).
\end{equation}
To see this, multiply the four affine indicators and sum over
facets. In the expansion any term that takes a constant or a
predecessor $u_{j-1}$ in place of $u_j$ omits a label, by taking
the largest such $j$. Thus \eqref{eq:star} applies.

By \eqref{eq:tuple} a tuple has odd multiplicity exactly when its slopes
are independent. Select one slope from each of the four sets, in any
order, maintaining independence. A $k$-dimensional subspace for $k\le3$
contains at most $k$ slopes of any set, so at each stage at least $5-k$
choices remain. This yields at least $5\cdot4\cdot3\cdot2=120$ tuples of
odd parity. There are only $120$ facets. Hence each of these tuples
occurs once and no other tuple occurs. In particular the four slope sets
coincide. Otherwise, start with a slope absent from a second set. It
gives five choices in that set while each of the other four initial
slopes gives at least four. We would obtain at least
$(5+4\cdot4)\cdot3\cdot2=126$ tuples.

Use the five common slopes as symbols. Each facet gives a word of
length four with distinct symbols in the order of its path edges.
Add the missing symbol in position zero. We thus have every
permutation of the five symbols, each once.

Across a tetrahedron missing an interior color $j$ of the path,
the shared edge on $j-1,j+1$ fixes $v_j+v_{j+1}$. For a common
slope $g$, write $g(v)+c_{j,g}$ for its affine indicator on $\mathcal S_j$.
Then
\[
                g(v_j+v_{j+1})+c_{j,g}+c_{j+1,g}
\]
is one precisely when $g$ is one of the two symbols in positions
$j,j+1$. Their unordered pair is therefore fixed. The other two
path edges are shared and the neighboring facet is distinct, so
the symbols in positions $j,j+1$ must be exchanged. At an endpoint
the three unchanged path edges force the exchange of position
zero with position one or four.

Number the symbols from zero to four. A word is now a permutation
$p$ from positions to symbols. Its neighbor of color $j$ is
$p\circ(j\,\,j{+}1)$, with indices modulo five. Renumbering from
one to five gives the graph of Theorem~\ref{thm:main}.
This argument also applies to the staircase quotient, which has
order $120$. Hence the two colored graphs are isomorphic up to a
permutation of the colors. Their complexes are PL homeomorphic,
so $M$ is the standard PL four-torus.
\end{proof}

\begin{remark}\label{rem:choice}
The minimizing complex has face vector $(5,75,250,300,120)$ by
\eqref{eq:euler}. The choice of the last two colors in
Section~\ref{sec:lower} matters even on the minimizing graph. Reorder
the colors, keeping the edge cocycle of the uniqueness proof. By
\eqref{eq:residue}, the triangles of colors $0,1,2$ correspond to orbits
of the two transpositions of colors $3,4$ acting by right multiplication
on $S_5$. If the transpositions meet, they generate $S_3$. The other
three generate $S_4$, so $e_{34}=120/24=5$. There are $20$ triangles
with six incident facets each. All $M_\tau$ have rank two by equality in
the proof of Proposition~\ref{prop:lower}.

If the transpositions are disjoint, they generate a group of order four.
The other three generate $S_3\times S_2$, so $e_{34}=10$, outside the
hypothesis of Proposition~\ref{prop:lower}. There are $30$ triangles
with four incident facets each. In this case all $M_\tau$ have rank one.
Indeed, the labels on the edges from any one color determine all other
labels in a facet, hence determine the facet by its word. Around the
square of four facets, the color-$3$ matching preserves $q$ and the
color-$4$ matching preserves $p$. As $a,b$ are fixed throughout, the
four distinct pairs $(p,q)$ form a rectangle
$\{p_1,p_2\}\times\{q_1,q_2\}$. Thus $M_\tau=(p_1+p_2)\otimes(q_1+q_2)$
has rank one.
\end{remark}

Since $1+\rank\pi_1(\T)=5$, the equalities $e_{ij}=5$ along a
cycle of colors make the minimizer \emph{weak semi-simple} in
the sense of Basak \cite[Definition~1]{B}. Agarwal and Basak
\cite[Remark~8]{AB} already noted this property of their example.
A \emph{semi-simple} crystallization of $\T$ would require
$e_{ij}=5$ for all ten pairs \cite[Definition~4]{BC}, hence
$f_1=50$ and $N=70$ by \eqref{eq:euler}. Theorem~\ref{thm:main}
rules this out.

\subsection*{The Gurau degree and the color group}
The Gurau degree $\mathcal D_G(M)$ is the minimum of the Gurau degrees
of the gems of $M$. We use the normalization of Casali, Cristofori,
Dartois, and Grasselli \cite{CCDG}. In dimension four their Corollary~24
gives $\mathcal D_G(M)=6(k(M)+\chi(M)-2)$, so $\mathcal D_G(\T)=342$.
For an individual gem of $\T$ the degree is $6(f_4/2-f_0+2)$ by
\cite[Theorem~22]{CCDG}. Thus Theorem~\ref{thm:classify} also classifies
all gems of $\T$ of minimum Gurau degree.

For each color, exchange the ends of every edge of that color.
These involutions generate the \emph{color group} $G_\Gamma$ of $\Gamma$.
Following Agarwal, Chbili, and Gupta \cite[Question~6.4]{ACG}, set
\[
    a(M)=\min\{|G_\Gamma|:\Gamma\text{ is a crystallization of }M\}.
\]
Connectedness gives a transitive action, which is regular exactly
for Cayley crystallizations \cite[Proposition~2.7]{ACG}. Thus
$a(M)\ge\Nmin(M)$, with equality if and only if some smallest
crystallization is Cayley.

The value $a(\T)=120$ already follows from \cite{ACG,BC}.
Up to isomorphism and permutation of colors, the graph on $S_5$
is the only Cayley crystallization of $\T$
\cite[Lemma~4.2 and Theorem~5.4(iii)]{ACG}. In every other case
a vertex stabilizer has order at least two. Since $|V(\Gamma)|\ge70$
by \cite[Theorem~1]{BC}, we have $|G_\Gamma|\ge2|V(\Gamma)|\ge140$
by \cite[Corollary~2.5]{ACG}. Theorem~\ref{thm:main} gives the
additional equality $a(\T)=\Nmin(\T)$. Combined with the Cayley
classification, this answers the last part of
\cite[Question~6.4]{ACG} in dimension four.

\begin{corollary}\label{cor:color}
The equality $a(M)=2k(M)+2$ holds for a closed connected PL
four-manifold $M$ if and only if $M$ is PL homeomorphic to
$S^4$, $\mathbb{RP}^4$, or $\T$.
\end{corollary}

\begin{proof}
Since $2k(M)+2=\Nmin(M)$, the equality requires a Cayley
crystallization. By \cite[Theorem~1.2(ii)]{ACG} only the three
manifolds listed admit one. For $S^4$, two vertices joined by
one edge of each color give a minimum-order Cayley crystallization.
For $\mathbb{RP}^4$ the Cayley crystallization of
\cite[Lemma~4.1]{ACG} has order $16$. This is minimal since
$\chi=1$ and $\rank\pi_1=1$ give $k\ge7$ by \cite[Theorem~1]{BC}.
For $\T$, Theorem~\ref{thm:main} exhibits a minimum-order
Cayley crystallization.
\end{proof}

\section{Balanced decompositions}\label{sec:faces}

\subsection{Reduction and realization}
We now allow several vertices of one color. The reduction to
five vertices uses $1$-dipoles \cite{CCDG,FG}. For the change in
vertex and facet counts and the iteration see Spreer and Tobin
\cite[Lemmas~5.7 and~5.9]{ST}. Swartz \cite[Remark~2.8]{Swartz}
observed in dimension three how such reductions and connected
sums relate minimal crystallizations to balanced face vectors.

The order complex of a decomposition of a closed topological
four-manifold gives a PL structure \cite[Proposition~3.11(b)]{FNOP}.
Standard PL cancellation \cite[\S3.1, proof of Theorem~4]{CCDG} and
Theorem~\ref{thm:cohom} then give the lower bound. We give an elementary
argument that also works for homology manifolds
(Remark~\ref{rem:homology}). It suffices to preserve homotopy type and
two incidence formulas.

\begin{proof}[Proof of Theorem~\ref{thm:balanced}]
Let $M$ be as in the theorem, and retain the values
$\nu=\dim H^1(M;\F)$ and $\chi=\chi(M)$ throughout the proof.
The facet number is even by Section~\ref{sec:top}.

\emph{Cancellation.} Let $\Gamma$ be the dual graph. If the subgraph
with color $c$ deleted has more than one component, connectedness gives
a $c$-edge $xy$ joining different components. Remove $x,y$ and for each
$d\ne c$ join their two former $d$-neighbors by a $d$-edge. For each
fixed $d$ the two neighbors are distinct and outside the removed pair,
since they belong to different components after deletion of color $c$.

For any $S\subseteq\Cset$ with $|S|\ge2$, the number of components
of $\Gamma_S$ drops by one if $c\notin S$ and stays the same
otherwise. To see this, the former neighbors of $x$ along colors
in $S\setminus\{c\}$ remain connected to each other. For two such
colors, the rest of the bicolored cycle connects the two neighbors
and avoids $y$. The path may have length zero.
The same argument applies at $y$. Every surviving part of an affected component
contains one of these neighbors, by following an old path to the
first encounter with $x$ or $y$. The new edges therefore merge two
components if $c\notin S$, or reconnect the one containing $xy$ if
$c\in S$.

In particular the graph stays connected. By \eqref{eq:residue}
an edge or triangle count decreases by one precisely when its set
of colors contains $c$. Thus
\[
 (f_0,f_1,f_2,N)\longmapsto(f_0-1,f_1-4,f_2-6,N-2).
\]
It follows that \eqref{eq:euler} persists with the original value
of $\chi$. So does \eqref{eq:triangle}. Indeed, if $c\in\{i,j,k\}$,
two edge counts on its right and $f_0$ decrease, so both sides
decrease by one. Otherwise only $e_{\ell m}$ and $f_0$ decrease
on the right and both sides stay unchanged. After $v-5$ moves
we have a contracted graph of order $N'=N-2(v-5)$.

\emph{Homotopy type.} Consider a single cancellation, with
complexes $K$ and $K'$ before and after the move.
In $K$, the union $D$ of the two removed facets is a $4$-ball.
They meet exactly in the tetrahedron opposite $c$. A shared
point with positive $c$-coordinate would also identify their two
distinct vertices of color $c$.

In $K'$ let $D'$ be the union of the four tetrahedra given by
the new gluings, one opposite each $d\ne c$. We claim that $D'$
is the cone with apex of color $c$ over the boundary of a
tetrahedron on the other four colors. Indeed, for distinct
$d,e\in\Cset\setminus\{c\}$, the tetrahedra opposite $d$ and $e$ share the
triangle on colors $\Cset\setminus\{d,e\}$. The path around $x$
in the old bicolored cycle, described above, identifies these
triangle copies using only surviving gluings. We thus have a
surjection from the indicated cone onto $D'$. Composing with
the map to the standard $4$-simplex given by color-indexed
barycentric coordinates gives the inclusion of the cone. Hence
the surjection is injective.

Now $K/D$ and $K'/D'$ are homeomorphic. On disjoint copies of
the surviving facets impose the unchanged gluings and collapse to
one point the eight closed tetrahedral faces formerly attached to
the removed facets. This gives $K/D$, since every gluing path
through the removed pair enters and leaves through these faces.
It also gives $K'/D'$, since the new gluings pair these faces and
their union maps onto $D'$. This argument allows several attaching
faces to belong to a single surviving facet.
Both $D$ and $D'$ are contractible CW subcomplexes,
so both quotient maps are homotopy equivalences
\cite[Propositions~0.16 and~0.17]{Hatcher}.

Consequently the terminal complex $K_*$ is homotopy equivalent to $M$.
Its facet sum is a nonzero mod-two cycle by the tetrahedral pairings.
Since there are no $5$-cells, its class generates $H_4(K_*;\F)\cong\F$.
A homotopy equivalence $K_*\to M$ sends this generator to the mod-two
fundamental class. Pulling back the chosen basis of $H^1(M;\F)$, we
obtain \eqref{eq:cup} and \eqref{eq:square} in any color order as in
Section~\ref{sec:top}. If $N'<120$, \eqref{eq:ten} gives a pair with at
most $\nu+3$ edges. Place this pair last. Proposition~\ref{prop:lower}
gives $N'\ge120$, a contradiction. This proves \eqref{eq:sharp}.

\emph{Realization.} Start with the staircase quotient. Replace one facet
$\sigma$ by a three-facet colored PL ball. We use the $0$--$2$ vertex
move \cite[\S2.3]{ST} for $k=1$ and the complementary dipoles of types
$2$ and $3$ \cite[p.~94, after Lemma~1]{FG} for $k=2$. Let $B$ be the
union of $k$ boundary tetrahedra of $\sigma$ and $A$ the union of the
others. If $I$ is the set of colors opposite the tetrahedra in $B$ and
$J$ its complement, then
\[
                B=\partial\Delta_I*\Delta_J,\qquad
                A=\Delta_I*\partial\Delta_J,
\]
where $\Delta_I$ is the simplex on $I$ and $*$ denotes the join. For
$|I|=1$ we take $\partial\Delta_I=\{\varnothing\}$, the identity for
joins. Thus $A$ and $B$ are PL $3$-balls meeting in their common
boundary. Take three copies $\sigma_0,\sigma_1,\sigma_2$ of $\sigma$ and
glue $B_0$ to $B_1$ and $A_1$ to $A_2$ by colors. The successive gluings
give PL $4$-balls with boundaries $A_0\cup A_1$ and $A_0\cup B_2$,
respectively. Indeed, at each step the attaching ball and the closure of
its complement in either boundary are PL $3$-balls, so one may identify
them with hemispheres. The identification $A_0\cup
B_2\cong\partial\sigma$ extends over the balls by coning, so the
replacement preserves the PL type and coloring.

The interior vertices are precisely the vertices of the middle copy
outside $A_1\cap B_1$. There is one for $k=1$ and none for $k=2$. The
changes in $(f_0,f_4)$ are therefore $(1,2)$ and $(0,2)$, respectively.
Applying the first replacement $v-5$ times and the second any number of
times realizes the claimed range.
\end{proof}

\begin{corollary}\label{cor:terminal}
In the setting of Theorem~\ref{thm:balanced}, suppose equality
holds in \eqref{eq:sharp}. Every sequence of the above cancellations
ending at a contracted graph yields the graph in
Theorem~\ref{thm:main}, up to isomorphism and a permutation of
the colors.
\end{corollary}

\begin{proof}
The terminal graph has order $120$ and satisfies the cochain
hypotheses in every color order. The proofs of
Lemmas~\ref{lem:betti} and~\ref{lem:path} use only
\eqref{eq:euler}--\eqref{eq:chi}, Lemma~\ref{lem:span} and
Proposition~\ref{prop:lower}, all valid with the original
parameters. Once the path is found, the reconstruction uses
the colored gluings and Lemmas~\ref{lem:det} and~\ref{lem:span}
in that order of colors.
\end{proof}

\subsection{All decompositions attaining equality}

On the dual graph the \emph{$0$--$2$ vertex move} acts as follows.
Replace an edge $uw$ of color $a$ by two edges $ux,yw$ of color
$a$ and join the new vertices $x,y$ by four parallel edges,
one of each other color. We call this operation an \emph{insertion}.
In the construction above, $u,x,y$ correspond to
$\sigma_0,\sigma_1,\sigma_2$, respectively. On bipartite graphs
this is the insertion of a melon in the terminology of
Gurau and Schaeffer \cite[\S3.2]{GS}.

\begin{theorem}\label{thm:classify}
In Theorem~\ref{thm:balanced}, equality in \eqref{eq:sharp} holds
precisely for the decompositions obtained from the staircase
quotient by $v-5$ successive $0$--$2$ vertex moves, up to
isomorphism and a permutation of the colors. In particular, at
equality the affine realization is PL homeomorphic to the standard
four-torus.
\end{theorem}

Corollary~\ref{cor:terminal} identifies the terminal graph.
It remains to show that at each step we can choose a cancellation
that undoes an insertion. Call two vertices joined by four
parallel edges a \emph{$4$-dipole}. We adapt the cut argument of
Spreer and Tobin \cite[Theorem~5.3(a) and Lemmas~5.9 and~5.10]{ST}
for the two-facet sphere. In dimension four their construction
has at least two vertex-disjoint $4$-dipoles after the first
insertion. Here there can be just one.

\begin{proof}
The construction already proves sufficiency and preserves PL type. For
necessity write $G_0$ for the graph of Theorem~\ref{thm:main}. We prove
by induction on the order that a graph $\Gamma$ in which every complete
sequence of $1$-dipole cancellations ends at $G_0$ can be obtained from
$G_0$ by insertions. Here we identify graphs up to isomorphism and a
permutation of the colors. Corollary~\ref{cor:terminal} supplies this
hypothesis, which passes to the result of any single cancellation.

If $\Gamma$ is contracted, we are done. Suppose $\Gamma$ contains a
$4$-dipole $x,y$. Write $ux,yw$ for their edges of the remaining color
$a$. The four vertices are distinct, since $\Gamma$ is connected of
order at least $120$ and color $a$ gives a matching. Deleting color $a$
leaves $\{x,y\}$ as a component. Thus we can cancel $ux$. Renaming the
surviving vertex $y$ as $u$ undoes the insertion on $uw$, as in
\cite[\S3]{BGRR}. Induction applies.

Suppose then that $\Gamma$ is not contracted and has no $4$-dipole.
Cancel an edge $pq$ of color $c$ to obtain $H$. In $H$ with color $c$
deleted, the four new edges $e_i$, one of each color $i\ne c$, form a
cut. Indeed, take as one side the former component of $p$ after deletion
of color $c$, with $p$ removed. Exactly the four new edges cross. For
distinct $i,j$ other than $c$, the subgraph of these colors contains
just two crossing edges $e_i,e_j$. They lie on the same cycle, since
every cycle crosses a cut evenly. No vertex is incident with all four
crossing edges. According to its side of the cut, such a vertex would
have been joined to $p$ or to $q$ in all four colors in $\Gamma$.

We need two observations about $G_0$ with color $c$ deleted. For these
observations number the positions along the remaining path and relabel
its four colors so that color $i$ exchanges positions $i$ and $i+1$ for
$1\le i\le4$. For a permutation let $A_j$ be the unordered set of its
first $j$ symbols, $1\le j\le4$. An edge of color $i$ fixes the three
sets $A_j$ for $j\ne i$, and these determine the edge, since the only
freedom is to exchange positions $i,i+1$.
\begin{enumerate}
\item Four edges, one of each color, lying pairwise on the
corresponding two-color cycles have a common endpoint. Indeed,
for each $j$ the edges of the other three colors agree on $A_j$
by the cycle condition. These four sets are nested, since each
two occur on an edge of a third color. They give a permutation
incident to all four edges.
\item Two edges of color $a$ lying together on an $a,d$-cycle
and on an $a,d'$-cycle coincide if $a,d,d'$ are distinct.
Indeed, the two cycles together force agreement on every
$A_j$ with $j\ne a$.
\end{enumerate}

The first observation excludes $H=G_0$. By induction $H$ is
obtained from $G_0$ by at least one insertion. Every $4$-dipole of $H$
must contain a crossing edge, since otherwise it was present in
$\Gamma$. Its endpoints are then separated, so at least three
of its edges cross the cut. Distinct $4$-dipoles are vertex-disjoint by
degree five, and there are only four crossing edges. Thus $H$ has
just one $4$-dipole, the one produced by the last insertion.

Let this insertion replace the edge $uw$ of color $a$ in a graph
$F$ by $ux,yw$ and the four edges joining $x,y$. If $a=c$,
all four crossing edges join $x,y$, which is impossible. Otherwise
the three $e_d$ with $d\ne a,c$ join $x,y$. For each such $d$,
the $a,d$-cycle through $e_d$ in $H$ is obtained from the
$a,d$-cycle through $uw$ in $F$ by replacing $uw$ with the
path $u,x,y,w$. Each of the three cycles in $H$ contains $e_a$.

If $F=G_0$, the second observation implies that $e_a$ is $ux$
or $yw$. Otherwise an edge of $F$ distinct from $uw$ would lie
with $uw$ on all three cycles in $F$. If $F\ne G_0$, the
preceding insertion created a $4$-dipole in $F$. The insertion
on $uw$ must have broken it, since $H$ has only one. Thus $uw$
was one of its four edges. At least two of the other three have
colors outside $\{a,c\}$. For either such color $d$ the $a,d$-cycle
in $H$ is the square $u,x,y,w,u$, again forcing $e_a$ to be $ux$
or $yw$. In either case all four crossing edges have a common
endpoint, a contradiction. This proves necessity, and each
insertion adds one vertex to the decomposition.
\end{proof}

\begin{remark}\label{rem:homology}
The inequality \eqref{eq:sharp}, Corollary~\ref{cor:terminal}
and Theorem~\ref{thm:classify} also hold for balanced
decompositions of closed connected
$\F$-homology four-manifolds satisfying \eqref{eq:condition}.
Indeed, the link argument of Section~\ref{sec:top} still gives
facet adjacency through every proper face. Connectedness then
gives a connected dual graph, since distinct adjacency components
could have no common face. The facet sum generates top homology,
as a cycle has equal coefficients across every tetrahedron.
Thus mod-two duality applies \cite[Lemma~3.1]{AFP}. This provides
all the topological input needed for the inequality and graph
reconstruction. The insertion argument uses only the terminal
graph conclusion.
\end{remark}

\subsection{The face vectors}
Return to $\T$. For $v=f_0$ and $m=f_4/2$, the incidence
counts in Section~\ref{sec:top} give, even without a coloring,
\[
                 (f_0,f_1,f_2,f_3,f_4)=(v,3v+m,2v+4m,5m,2m).
\]
The balanced range is $v,m\in\Z$, $v\ge5$, $m\ge v+55$.
Define $h$ by
\[
     \sum_{j=0}^5 h_j t^j
       =\sum_{j=0}^5 f_{j-1} t^j(1-t)^{5-j},\qquad f_{-1}=1 .
\]
With reduced Betti numbers $\widetilde\beta_i$, the modification
used in \cite[\S1]{Murai} is $h''_5=\widetilde\beta_4$ and
\[
      h''_j=h_j-\binom5j\sum_{i=1}^j(-1)^{j-i}
             \widetilde\beta_{i-1}\qquad (0\le j<5).
\]
For $\T$ the reduced Betti numbers are $(0,4,6,4,1)$, so
$h''=h-(0,0,40,20,10,-2)$. Substitution gives
\begin{equation}\label{eq:h}
 \begin{gathered}
 h''=(1,a,b,b,a,1),\qquad
 a=f_0-5,\qquad b=f_1-4f_0-30,\\
                         f_4=70+2a+2b .
 \end{gathered}
\end{equation}

\begin{corollary}\label{cor:h}
The modified $h$-vectors of balanced simplicial cell decompositions
of $\T$ are precisely $(1,a,b,b,a,1)$ with integers $a\ge0$,
$b\ge25$. The least such vector, $(1,0,25,25,0,1)$, is minimal
in Murai's order among all simplicial cell decompositions of $\T$.
\end{corollary}

\begin{proof}
The range follows from Theorem~\ref{thm:balanced} and \eqref{eq:h}.
Its least vector is that of the Steinberg torus \cite[p.~100]{MuraiJ}.
In Murai's order \cite[\S3, Problems~3.3 and~3.4]{Murai}, a
difference with endpoints reset to one must be the $h$-vector
of a simplicial cell sphere. This gives componentwise comparison
here, since the parity condition in the Stanley--Masuda criterion
\cite[Theorem~1.1]{Murai} is automatic for symmetric vectors of
length six. A smaller vector would have $a=0$, hence five vertices.
These give a coloring, contradicting the balanced bound.
\end{proof}

Thus the sharp balanced bound for $\T$ is $h_2\ge65$. For comparison, on
any $M$ as in Theorem~\ref{thm:balanced} we have
$h_2=f_1-4v+10\ge10\rank\pi_1(M)\ge10\nu$ by Klee
\cite[Theorem~5.3]{Klee} in the balanced case and Murai and Novik
\cite[Theorem~1.3]{MN} even without a coloring. The required
connectedness of links in codimension at least two follows from
local homology. Substitution in \eqref{eq:euler} using \eqref{eq:chi}
gives the general bound
\[
  f_4=2h_2+2v-20+6\chi\ge8\nu+2v+28\ge70+2(v-5).
\]

Corollary~\ref{cor:h} excludes $(1,0,0,0,0,1)$ even without a
coloring. Murai's proposed factorial bound \cite[Problem~7]{MuraiO} in
dimension four is equivalent to $a+b\ge25$ by \eqref{eq:h}.
Since $b=h_2-40\ge0$, a counterexample would have to be
unbalanced with $1\le a\le24$ and $0\le b\le24-a$, hence have
between $6$ and $29$ vertices. Our argument leaves open whether
such a decomposition exists.

\enlargethispage{2\baselineskip}

\end{document}